\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=14mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erdős Problem 998: A Short, Lean-Verified Proof by Small Returns of an Irrational Rotation},pdfauthor={C. M. Hong}}
\newtheorem*{mainthm}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf 1}

\newcommand{\problem}[1]{\href{https://www.erdosproblems.com/998}{#1}}
\title[Erd\H{o}s Problem 998: Small Returns of an Irrational Rotation]{Erd\H{o}s Problem 998:\\ A Short, Lean-Verified Proof by Small Returns of an Irrational Rotation}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{26 December 2026}

\makeatletter
\def\@settitle{\begin{center}\bfseries\MakeUppercase{\@title}\end{center}\vspace{-5pt}}
\makeatother
\newcommand{\mathlibversion}{\href{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}{Mathlib v4.37.1}}
\newcommand{\leanarchive}{\href{https://doi.org/10.5281/zenodo.25678748}{Lean archive on Zenodo}}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of \problem{Erd\H{o}s Problem 998} that is significantly shorter and more elementary than Kesten's original proof of necessity. Using small positive returns and rounding, we determine the exact range of admissible window widths for each tolerance $0<\varepsilon\le1/3$. A valid window of width $\delta$ gives the discrepancy bound $\varepsilon/\delta$.
\end{abstract}
\maketitle\vspace{-8pt}
\raggedbottom
\setlength{\abovedisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
Let $\alpha$ be irrational, $0\le u<v\le1$ and $L=v-u$. Write $\{x\}$ for the fractional part and $\|x\|$ for distance to $\Z$. Put $D_n=\sum_{i=1}^n(\ind_{[u,v)}(\{i\alpha\})-L)$. Earlier short proofs include~\cite{FKS,Pet}. For symmetric return tests see~\cite[Lemma~3.4(1)]{BSW} and~\cite[Lemma~4(1)]{B}. The remark after Theorem~3.1 in~\cite{BSW} identifies $1/3$ as the optimal limsup separation constant. We treat one-sided returns.
\begin{mainthm}
The sequence $(D_n)$ is bounded exactly when $L\in\Z\alpha+\Z$~\cite{H,O,K}. More precisely, for $\delta>0$ and $0<\varepsilon\le1/3$,
\[
 \bigl(\forall k\in\N,\ \{k\alpha\}<\delta\ \Rightarrow\ \|kL\|<\varepsilon\bigr)
 \quad\Longleftrightarrow\quad
 L=z\alpha+b\ \text{for some }z,b\in\Z\text{ with }|z|\delta\le\varepsilon .
\]
Thus the largest admissible width is $\varepsilon/|z|$ if $z\ne0$, and every width works if $z=0$. In either case a valid window gives $|D_n|\le\varepsilon/\delta$ for every $n$.
\end{mainthm}
\begin{proof}
If $L=z\alpha+b$, the identity $\ind_{[u,v)}(\{x\})-L=\{x-v\}-\{x-u\}$ makes the two sums differ by a shift of $z$ indices. Hence $|D_n|\le|z|$. Also $\|kL\|\le|z|\{k\alpha\}$, proving sufficiency.

If $(D_n)$ is bounded, choose $D_i,D_j$ within $1/3$ of its supremum and infimum respectively. A small enough right shift preserves the first $\max(i,j)$ indicator values, even at endpoints. Thus for all sufficiently small $\{k\alpha\}$,
$D_{k+i}=D_k+D_i$ and $D_{k+j}=D_k+D_j$. Comparing with the extremes gives $|D_k|<1/3$, hence $\|kL\|<1/3$.

Assume the return test. We use a rounding observation~\cite[Lemma~3.2]{BSW}, \cite[Lemma~3(1)]{B}. If $\|mx\|<1/3$ for all $m\ge0$, the nearest integers satisfy $b_{m+1}=b_m+b_1$ since the three errors total less than one in absolute value. Thus $|m(x-b_1)|<1/3$ for all $m$, forcing $x\in\Z$. Already $b_2=2b_1$ gives $\|x\|<1/6$ when $\|x\|,\|2x\|<1/3$. Hence $\{k\alpha\}<\delta/2$ implies $\|kL\|<1/6$.

Choose integers $q>0,p$ with $0<\beta=q\alpha-p<\min(1,\delta/2)$. Subtracting two close fractional parts in time order gives an arbitrarily small nonzero step. A negative step~$-s$ becomes $1-s\lfloor1/s\rfloor\in(0,s)$ modulo one by irrationality.

Write $qL=a+\gamma$ with $a\in\Z$, $|\gamma|<1/6$, and put $c=\gamma/\beta$. For integers $k\ge0$, $P\ge k\alpha$, take $d=P-k\alpha$, $m=\lceil d/\beta\rceil$. Then $\{(k+mq)\alpha\}=m\beta-d\in[0,\beta)$, so
\[
 \|kL+c(P-k\alpha)\|\le\|(k+mq)L\|+|m\gamma-cd|<1/6+1/6=1/3.
\]
Taking $k=0$ and every $P\ge0$ forces $c=z\in\Z$. Now $\|k(L-z\alpha)\|<1/3$ for every $k$, so $L-z\alpha\in\Z$.

If $|z|\delta>\varepsilon$, multiples of an arbitrarily small positive step give a return $t=\{k\alpha\}$ in $[\varepsilon/|z|,\min(\delta,2\varepsilon/|z|))$. Then $\varepsilon\le |z|t<2\varepsilon\le1-\varepsilon$, contradicting $\|kL\|<\varepsilon$.
\end{proof}
\noindent\textit{Sharpness.} For $L=1/3$ we have $\|kL\|\le1/3$ for all $k$, yet $L\notin\Z\alpha+\Z$. Thus equality at $1/3$ and every larger tolerance fail.\par
\noindent\textit{Endpoints.} For $\alpha=\sqrt2-1$, $u=1/4$, $v=u+\alpha$, we have $|D_n|\le1$. Neither endpoint is on the zero orbit~\cite{E,P}, since $\{m\alpha\}=v$ would give $\{(m-1)\alpha\}=u$, impossible by irrationality.\par\smallskip
\noindent{\footnotesize\textbf{Formal verification.} \leanarchive{}. In Lean~4.37.1 with \mathlibversion, \texttt{Book998.window\_iff} and \texttt{discrepancy\_of\_window} give the quantitative test and bound. The archive also verifies the classical criterion, sharpness and example. Lean kernel and Nanoda replay passed with only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Source ID \texttt{2f70adea86efd206}.\par}
\par\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} 
The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.\par}


\begin{thebibliography}{9}
\bibitem{H} E. Hecke, \"Uber analytische Funktionen und die Verteilung von Zahlen mod. eins, Abh. Math. Sem. Univ. Hamburg \textbf{1} (1922), 54--76.
\bibitem{O} A. Ostrowski, Mathematische Miszellen. IX. Notiz zur Theorie der Diophantischen Approximationen, Jahresber. Dtsch. Math.-Ver. \textbf{36} (1927), 178--180.
\bibitem{K} H. Kesten, \href{https://doi.org/10.4064/aa-12-2-193-212}{On a conjecture of Erd\H{o}s and Sz\"usz related to uniform distribution mod~1}, Acta Arith. \textbf{12} (1966), 193--212.
\bibitem{E} T. F. Bloom (ed.), Erd\H{o}s Problem 998, \url{https://www.erdosproblems.com/998}.
\bibitem{P} Codex and GPT-5.6 Sol, \href{https://github.com/plby/lean-proofs/blob/8822f7ddef30fadbd92e1c6ab4ed897af356af5e/src/latest/ErdosProblems/Erdos998.lean}{\texttt{plby/lean-proofs}, Erd\H{o}s 998 (Lean)}, revision \texttt{8822f7d} (2026).
\bibitem{FKS} H. Furstenberg, H. Keynes and L. Shapiro, Prime flows in topological dynamics, Israel J. Math. \textbf{14} (1973), 26--38.
\bibitem{Pet} K. Petersen, \href{https://www.numdam.org/item/CM_1973__26_3_313_0/}{On a series of cosecants related to a problem in ergodic theory}, Compositio Math. \textbf{26} (1973), 313--317.
\bibitem{BSW} M. Beiglb\"ock, C. Steineder and R. Winkler, \href{https://doi.org/10.1016/j.topol.2005.06.003}{Sequences and filters of characters characterizing subgroups of compact Abelian groups}, Topology Appl. \textbf{153} (2006), 1682--1695.
\bibitem{B} M. Beiglb\"ock, \href{https://doi.org/10.1016/j.jnt.2007.04.006}{Strong characterizing sequences of countable groups}, J. Number Theory \textbf{127} (2007), 145--152, Lemmas 3--4.
\end{thebibliography}
\end{document}